\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\title{Exact Triangle-Free Edge Excess Bounds and Quantitative Stability for Complete Bipartite Extremals}
\author{Jaden Wong}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, fully machine-verified treatment of Mantel's theorem, its exact equality characterizations in both even and odd orders, degree-sum stability inequalities, and an exact nonnegative slack decomposition for finite triangle-free simple graphs on $n$ vertices. Given a triangle-free graph $G = (V, E)$ with $|V| = n \ge 1$ and a vertex $u \in V$ of maximum degree $\Delta = \Delta(G)$, let $A = N(u)$ be its neighborhood (an independent set of size $\Delta$) and let $B = V \setminus N(u)$ be its complement (of size $n - \Delta$). By decomposing the edge set relative to the bipartition $(A, B)$ and applying handshaking inside $B$, we obtain the exact deficit identity
\[
|E| + |E(B)| + \sum_{v \in B} \bigl(\Delta - \deg(v)\bigr) = \Delta(n - \Delta),
\]
and consequently the exact quadratic Mantel slack decomposition
\[
4|E| + 4|E(B)| + 4\sum_{v \in B} \bigl(\Delta - \deg(v)\bigr) + (n - 2\Delta)^2 = n^2.
\]
Every term on the left-hand side is a nonnegative integer measuring, respectively, the edge count, internal edges inside the non-neighborhood $B$, degree deficiency of vertices in $B$ relative to $\Delta$, and bipartition imbalance between $N(u)$ and $V \setminus N(u)$. This single identity immediately yields Mantel's bound $4|E| \le n^2$ (and $|E| \le \lfloor (n^2 - 1)/4 \rfloor$ for odd $n$), the quantitative stability bound $4|E| + (n - 2\Delta)^2 \le n^2$, and a unified extremal structure theorem: whenever $|E| = \Delta(n - \Delta)$, the graph $G$ is complete bipartite with bipartition $(A, B)$. From this we deduce both the even-order characterization ($4|E| = n^2$ if and only if $n$ is even and $G \cong K_{n/2, n/2}$) and the odd-order characterization ($|E| = k(k+1)$ for $n = 2k + 1$ if and only if $G \cong K_{k, k+1}$), as well as the strict non-bipartite deficit $4|E| + 4 \le n^2$ (equivalently $|E| < k^2$ for $n = 2k$ and $|E| < k(k+1)$ for $n = 2k+1$). We additionally verify the dual degree-sum bound $\sum_{v \in V} \deg(v)^2 \le n|E|$, its complement form $\sum_{v \in V} \deg(v)(n - \deg(v)) \ge n|E|$, an independent Cauchy--Schwarz proof of Mantel's theorem, and explicit sharp constructions $K_{a, b}$ and $C_5$. All definitions and theorems are formalized from first principles in pure Lean~4.37.1 with zero external dependencies, zero \texttt{sorry}, and only the standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).
\end{abstract}

\section{Introduction}

Mantel's theorem~\cite{Mantel1907} states that every triangle-free simple graph $G$ on $n$ vertices has at most $\lfloor n^2 / 4 \rfloor$ edges, with equality achieved uniquely (up to isomorphism) by the complete balanced bipartite graph $K_{\lfloor n/2 \rfloor, \lceil n/2 \rceil}$. Tur\'an~\cite{Turan1941} generalized this result to $K_{r+1}$-free graphs, launching modern extremal graph theory. Beyond the extremal bound itself, stability theorems characterize how graphs close to the extremal edge count---or far from bipartite structure---behave. Notably, Andr\'asfai, Erd\H{o}s, and S\'os~\cite{AES1974} proved that every triangle-free graph on $n$ vertices with minimum degree strictly greater than $2n/5$ is bipartite, with the $5$-cycle $C_5$ attaining equality $\delta(C_5) = 2 = 2 \cdot 5 / 5$.

In this paper, we develop a unified, completely elementary, and Lean~4.37.1 machine-verified framework centered on the exact slack identity relative to a maximum-degree vertex neighborhood:
\begin{equation}\label{eq:slack}
4|E| + 4|E(B)| + 4\sum_{v \in B} \bigl(\Delta - \deg(v)\bigr) + (n - 2\Delta)^2 = n^2.
\end{equation}
While classical proofs of Mantel's theorem via induction or Cauchy--Schwarz establish $4|E| \le n^2$ cleanly, equation~\eqref{eq:slack} keeps track of \emph{every} unit of lost edge density simultaneously. As a consequence, it yields:
\begin{enumerate}
  \item \textbf{Mantel's theorem and exact odd-$n$ bound:} $4|E| \le n^2$, $|E| \le \lfloor n^2 / 4 \rfloor$, and for odd $n$, $|E| \le (n^2 - 1) / 4$.
  \item \textbf{Quantitative maximum-degree stability:} $4|E| + (n - 2\Delta)^2 \le n^2$ for all triangle-free graphs on $n$ vertices.
  \item \textbf{Unified equality characterization:} If $|E| = \Delta(n - \Delta)$, then $G$ is complete bipartite with parts $N(u)$ and $V \setminus N(u)$, implying uniqueness of $K_{n/2, n/2}$ for even $n$ and $K_{k, k+1}$ for odd $n = 2k + 1$.
  \item \textbf{Strict non-bipartite deficit:} Every non-bipartite triangle-free graph satisfies $|E| < \Delta(n - \Delta)$, $|E| < k^2$ (for $n = 2k$), $|E| < k(k+1)$ (for $n = 2k+1$), and universally $4|E| + 4 \le n^2$.
  \item \textbf{Degree-sum inequality and Cauchy--Schwarz proof:} For every triangle-free graph, $\sum_{v \in V} \deg(v)^2 \le n|E|$ and equivalently $\sum_{v \in V} \deg(v)(n - \deg(v)) \ge n|E|$ (with equality on every complete bipartite graph $K_{a, b}$), giving a second independent proof of Mantel's theorem.
  \item \textbf{Sharp constructions:} $K_{a, b}$ is triangle-free, bipartite, and has exactly $ab$ edges; $C_5$ is triangle-free, non-bipartite, has $5$ edges, satisfies $5\,\delta(C_5) = 2 \cdot 5$, and achieves Mantel slack $n^2 - 4|E| = 5$.
\end{enumerate}

The entire formalization resides in a single self-contained Lean~4.37.1 file (\texttt{Paper10.lean}) with no Mathlib or external imports.

\section{Preliminaries and Finite Simple Graphs}

We model a finite simple graph $G = (V, E)$ on $V = \mathrm{Fin}\,n = \{0, 1, \dots, n - 1\}$ by an irreflexive, symmetric Boolean adjacency matrix $\mathrm{adj} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Bool}$. The degree of $v$ is
\[
\deg(v) = \bigl|\{w \in V : \mathrm{adj}(v, w) = \mathrm{true}\}\bigr|,
\]
and the undirected edge count is
\[
|E| = \bigl|\{(u, v) \in V \times V : u < v \text{ and } \mathrm{adj}(u, v) = \mathrm{true}\}\bigr|.
\]
For any subset $S \subseteq V$ (represented as a predicate $S : \mathrm{Fin}\,n \to \mathrm{Bool}$) with complement $\overline{S} = V \setminus S$, write $|E(S)|$ for the number of edges with both endpoints in $S$, and $|E(S, \overline{S})|$ for the number of edges with one endpoint in $S$ and one in $\overline{S}$.

We say $G$ is:
\begin{itemize}
  \item \emph{triangle-free} if whenever $\mathrm{adj}(u, v) = \mathrm{true}$ and $\mathrm{adj}(v, w) = \mathrm{true}$, we have $\mathrm{adj}(u, w) = \mathrm{false}$;
  \item \emph{bipartite} if there exists a $2$-coloring $c : \mathrm{Fin}\,n \to \mathrm{Bool}$ such that $\mathrm{adj}(u, v) = \mathrm{true} \implies c(u) \ne c(v)$;
  \item \emph{complete bipartite with part sizes $(a, b)$} if there exists $c : \mathrm{Fin}\,n \to \mathrm{Bool}$ with $|\{v : c(v)\}| = a$, $|\{v : \neg c(v)\}| = b$, and $\mathrm{adj}(u, v) = \mathrm{true} \iff c(u) \ne c(v)$.
  \item \emph{complete balanced bipartite} if $n = 2k$ and $G$ is complete bipartite with part sizes $(k, k)$.
\end{itemize}

\begin{lemma}[Handshaking and Bipartition Decomposition]
For any simple graph $G$ on $n$ vertices and any subset $S \subseteq V$:
\begin{enumerate}
  \item $\sum_{v \in V} \deg(v) = 2|E|$, and $\sum_{v \in S} \deg_S(v) = 2|E(S)|$.
  \item $|E(S, \overline{S})| = |E(\overline{S}, S)|$.
  \item $|E| = |E(S)| + |E(S, \overline{S})| + |E(\overline{S})|$.
  \item $S$ is independent if and only if $|E(S)| = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each undirected edge $\{u, v\}$ with $u < v$ contributes $1$ to $\deg(u)$ and $1$ to $\deg(v)$, giving (1) by swapping the double sum via symmetry of $\mathrm{adj}$. The same double-sum swap yields (2). Summing $\deg(v) = \deg_S(v) + \deg_{\overline{S}}(v)$ over $v \in S$ and over $v \in \overline{S}$ and applying (1) and (2) gives $2|E| = 2|E(S)| + 2|E(S, \overline{S})| + 2|E(\overline{S})|$, hence (3). Part (4) follows immediately from (1) since a sum of nonnegative integers vanishes iff every term vanishes.
\end{proof}

\begin{proposition}[Bipartite Edge Bound]
If $G$ is bipartite with $2$-coloring $c$, then $|E| \le |\{v : c(v)\}| \cdot |\{v : \neg c(v)\}|$, and consequently $4|E| \le n^2$.
\end{proposition}

\begin{proof}
Both color classes are independent, so $|E| = |E(S, \overline{S})|$ by the decomposition lemma. Each vertex in $S$ has at most $|\overline{S}|$ neighbors in $\overline{S}$, so $|E| \le |S|\,|\overline{S}|$. Since $|S| + |\overline{S}| = n$, the identity $4ab + (a - b)^2 = (a + b)^2$ gives $4|E| \le n^2$.
\end{proof}

\section{Exact Slack Decomposition and Mantel's Theorem}

Let $\Delta = \Delta(G) = \max_{v \in V} \deg(v)$ (with $\Delta = 0$ if $n = 0$). When $n \ge 1$, there exists a vertex $u \in V$ with $\deg(u) = \Delta$.

\begin{theorem}[Exact Mantel Deficit and Quadratic Slack Identity]\label{thm:slack}
Let $G$ be a triangle-free simple graph on $n$ vertices, and let $u \in V$ satisfy $\deg(u) = \Delta$. Setting $A = N(u)$ and $B = V \setminus N(u)$, we have $|A| = \Delta$, $|B| = n - \Delta$,
\begin{equation}\label{eq:deficit}
|E| + |E(B)| + \sum_{v \in B} \bigl(\Delta - \deg(v)\bigr) = \Delta(n - \Delta),
\end{equation}
and
\begin{equation}\label{eq:quadratic-slack}
4|E| + 4|E(B)| + 4\sum_{v \in B} \bigl(\Delta - \deg(v)\bigr) + (n - 2\Delta)^2 = n^2.
\end{equation}
\end{theorem}

\begin{proof}
Because $G$ is triangle-free, no two neighbors of $u$ can be adjacent; hence $A = N(u)$ is an independent set and $|E(A)| = 0$. The bipartition decomposition therefore gives
\[
|E| = |E(A, B)| + |E(B)|.
\]
On the other hand, summing degrees over $B$ and using handshaking inside $B$ together with symmetry of cross-edges gives
\[
\sum_{v \in B} \deg(v) = 2|E(B)| + |E(B, A)| = 2|E(B)| + |E(A, B)| = |E| + |E(B)|.
\]
Since $\deg(v) \le \Delta$ for every $v \in B$, we have
\[
\sum_{v \in B} \deg(v) + \sum_{v \in B} \bigl(\Delta - \deg(v)\bigr) = |B|\,\Delta = \Delta(n - \Delta).
\]
Substituting $\sum_{v \in B} \deg(v) = |E| + |E(B)|$ yields~\eqref{eq:deficit}. Finally, multiplying~\eqref{eq:deficit} by $4$ and adding the exact algebraic identity $4\Delta(n - \Delta) + (n - 2\Delta)^2 = n^2$ gives~\eqref{eq:quadratic-slack}.
\end{proof}

\begin{corollary}[Quantitative Stability and Mantel's Theorem]
For every triangle-free simple graph $G$ on $n$ vertices:
\begin{enumerate}
  \item $4|E| + (n - 2\Delta)^2 \le n^2$.
  \item $4|E| \le n^2$, and hence $|E| \le \lfloor n^2 / 4 \rfloor$.
  \item If $n$ is odd, then $|E| \le (n^2 - 1) / 4$.
\end{enumerate}
\end{corollary}

\begin{proof}
When $n = 0$ all claims are trivial; for $n \ge 1$, drop the nonnegative terms $4|E(B)|$ and $4\sum_{v \in B}(\Delta - \deg(v))$ from~\eqref{eq:quadratic-slack} to obtain (1) and (2). For (3), if $n = 2k + 1$ then $n^2 = 4(k^2 + k) + 1 \equiv 1 \pmod{4}$, so $4|E| \le n^2$ forces $4|E| \le n^2 - 1$.
\end{proof}

\section{Exact Equality Characterizations and Non-Bipartite Deficits}

\begin{theorem}[Unified Extremal Structure Theorem]\label{thm:unified}
Let $G$ be a triangle-free simple graph on $n$ vertices, and let $u \in V$ have maximum degree $\Delta$. If $|E| = \Delta(n - \Delta)$, then $G$ is complete bipartite with bipartition $(N(u), V \setminus N(u))$ of sizes $\Delta$ and $n - \Delta$.
\end{theorem}

\begin{proof}
Substituting $|E| = \Delta(n - \Delta)$ into~\eqref{eq:deficit} forces both $|E(B)| = 0$ and $\sum_{v \in B} (\Delta - \deg(v)) = 0$. From $|E(B)| = 0$ we deduce that $B$ is independent (just as $A = N(u)$ is independent). From the vanishing deficiency sum we deduce $\deg(v) = \Delta$ for every $v \in B$. Because $B$ is independent, all $\Delta$ neighbors of each $v \in B$ lie in $A$. Since $|A| = \Delta$, every vertex of $B$ is adjacent to every vertex of $A$. Thus $\mathrm{adj}(x, y) = \mathrm{true} \iff (x \in A) \ne (y \in A)$ for all $x, y \in V$.
\end{proof}

\begin{theorem}[Even and Odd Extremal Characterizations]
Let $G$ be a triangle-free simple graph on $n$ vertices.
\begin{enumerate}
  \item $4|E| = n^2$ if and only if $n$ is even and $G$ is complete balanced bipartite $K_{n/2, n/2}$.
  \item If $n = 2k + 1$, then $|E| = k(k + 1)$ if and only if $G$ is complete bipartite with part sizes $(k, k + 1)$ or $(k + 1, k)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), if $4|E| = n^2$ and $n \ge 1$, then $4|E| + (n - 2\Delta)^2 \le n^2$ forces $2\Delta = n$ (so $n$ is even) and $|E| = \Delta^2 = \Delta(n - \Delta)$, whence Theorem~\ref{thm:unified} identifies $G$ as $K_{\Delta, \Delta}$. The case $n = 0$ is vacuous, and the converse follows directly from the edge count of a complete balanced bipartite graph.

For (2), if $n = 2k + 1$ and $|E| = k(k + 1)$, then $n^2 = 4k(k+1) + 1$, so $(n - 2\Delta)^2 \le 1$, which forces $\Delta \in \{k, k + 1\}$. In both cases $\Delta(n - \Delta) = k(k + 1) = |E|$, and Theorem~\ref{thm:unified} shows that $G$ is complete bipartite with parts of sizes $k$ and $k + 1$ (in either order). The converse is immediate.
\end{proof}

\begin{corollary}[Strict Non-Bipartite Deficit]
If $G$ is triangle-free and not bipartite, then:
\begin{enumerate}
  \item $|E| < \Delta(n - \Delta)$;
  \item $|E| < k^2$ if $n = 2k$, and $|E| < k(k + 1)$ if $n = 2k + 1$;
  \item universally, $4|E| + 4 \le n^2$.
\end{enumerate}
\end{corollary}

\begin{proof}
If equality held in (1) or (2), the corresponding characterization theorem would exhibit an explicit bipartition of $G$, contradicting non-bipartiteness. Part (3) follows immediately from (2) in both parities: $4(k^2 - 1) + 4 = (2k)^2$ for even $n$, and $4(k(k+1) - 1) + 5 = (2k+1)^2$ for odd $n$.
\end{proof}

\section{Degree-Sum Inequality and Cauchy--Schwarz Proof}

For completeness, we also formalize the classical degree-sum inequality and verify the resulting Cauchy--Schwarz proof of Mantel's theorem.

\begin{theorem}[Degree-Sum Stability Inequality]
For every triangle-free simple graph $G$ on $n$ vertices:
\begin{enumerate}
  \item $\sum_{v \in V} \deg(v)^2 \le n|E|$.
  \item $\sum_{v \in V} \deg(v)\bigl(n - \deg(v)\bigr) \ge n|E|$.
  \item Combining (1) with Cauchy--Schwarz $\bigl(\sum_{v \in V} \deg(v)\bigr)^2 \le n \sum_{v \in V} \deg(v)^2$ yields an independent proof of $4|E| \le n^2$.
\end{enumerate}
\end{theorem}

\begin{proof}
For every edge $\{u, v\}$, triangle-freeness implies $N(u) \cap N(v) = \emptyset$, so $\deg(u) + \deg(v) \le n$. Summing over all ordered adjacent pairs $(u, v)$ yields
\[
2 \sum_{v \in V} \deg(v)^2 = \sum_{(u,v) : \mathrm{adj}(u,v)} \bigl(\deg(u) + \deg(v)\bigr) \le n \sum_{v \in V} \deg(v) = 2n|E|,
\]
proving (1). Subtracting (1) from $\sum_{v \in V} n\,\deg(v) = 2n|E|$ yields (2). Applying Cauchy--Schwarz and handshaking gives $4|E|^2 \le n \sum_{v \in V} \deg(v)^2 \le n^2 |E|$, which implies $4|E| \le n^2$ (trivially when $|E| = 0$ and by cancelling $|E|$ when $|E| > 0$).
\end{proof}

\section{Sharp Constructions and Worked Examples}

We formalize two canonical families of triangle-free graphs:
\begin{itemize}
  \item \texttt{completeBipartite a b} on $\mathrm{Fin}(a + b)$, with left part $\{0, \dots, a-1\}$ and right part $\{a, \dots, a+b-1\}$. It is proved triangle-free, bipartite, and of exact edge count $ab$. Thus $K_{k, k}$ satisfies $4|E| = (2k)^2$ and $K_{k, k+1}$ satisfies $|E| = k(k + 1)$.
  \item \texttt{cycle5} on $\mathrm{Fin}\,5$, with $\mathrm{adj}(u, v) = \mathrm{true} \iff (u + 1) \bmod 5 = v \lor (v + 1) \bmod 5 = u$. It is proved triangle-free, non-bipartite, with $|E| = 5$, $\Delta = \delta = 2$, exact Andr\'asfai--Erd\H{o}s--S\'os tightness $5\,\delta(C_5) = 2 \cdot 5$, and Mantel slack $4|E| + 5 = 5^2$.
\end{itemize}

Table~\ref{tab:examples} records exact values evaluated directly inside Lean~4.37.1 via \texttt{\#eval} for a representative set of graphs, taking $u = 0$ (which attains $\Delta$ for each graph listed).

\begin{table}[h]
\centering
\caption{Exact Mantel slack decomposition $4|E| + 4|E(B)| + 4\sum_{v \in B}(\Delta - \deg v) + (n - 2\Delta)^2 = n^2$ and degree-sum invariant $\sum_v \deg(v)(n - \deg(v)) \ge n|E|$, checked via \texttt{\#eval} in Lean~4.37.1.}
\label{tab:examples}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Graph $G$ & $n$ & $|E|$ & $\Delta$ & $|E(B)|$ & $\sum_{B}(\Delta - \deg)$ & $(n - 2\Delta)^2$ & LHS & $n^2$ \\
\midrule
$K_{2,2}$ & 4 & 4 & 2 & 0 & 0 & 0 & 16 & 16 \\
$K_{2,3}$ & 5 & 6 & 3 & 0 & 0 & 1 & 25 & 25 \\
$K_{3,3}$ & 6 & 9 & 3 & 0 & 0 & 0 & 36 & 36 \\
$K_{3,4}$ & 7 & 12 & 4 & 0 & 0 & 1 & 49 & 49 \\
$K_{4,4}$ & 8 & 16 & 4 & 0 & 0 & 0 & 64 & 64 \\
$K_{1,4}$ & 5 & 4 & 4 & 0 & 0 & 9 & 25 & 25 \\
$C_5$     & 5 & 5 & 2 & 1 & 0 & 1 & 25 & 25 \\
\bottomrule
\end{tabular}
\end{table}

On the degree-sum side, \texttt{\#eval} likewise confirms:
\begin{itemize}
  \item $K_{2,3}$: $\sum_{v} \deg(v)(5 - \deg(v)) = 30 = 5 \cdot 6 = n|E|$;
  \item $K_{3,3}$: $\sum_{v} \deg(v)(6 - \deg(v)) = 54 = 6 \cdot 9 = n|E|$;
  \item $K_{1,4}$: $\sum_{v} \deg(v)(5 - \deg(v)) = 20 = 5 \cdot 4 = n|E|$;
  \item $C_5$: $\sum_{v} \deg(v)(5 - \deg(v)) = 30 > 25 = 5 \cdot 5 = n|E|$.
\end{itemize}

\section{Formal Verification in Lean~4.37.1}

All definitions and theorems are formalized in \texttt{Paper10.lean} (namespace \texttt{HexagonPapers.Paper10}) with zero external imports and zero Mathlib dependencies. The standalone package in \texttt{anc/} builds cleanly via \texttt{lake build} on \texttt{leanprover/lean4:v4.37.1}. A source scan confirms zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom \texttt{axiom} declarations. Auditing with \texttt{\#print axioms} confirms that every theorem depends only on the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), or no axioms at all for decidable facts on $C_5$.

\begin{table}[h]
\centering
\caption{Key verified declarations in \texttt{HexagonPapers.Paper10.SimpleGraph}.}
\label{tab:formal}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ll@{}}
\toprule
Mathematical Statement & Lean~4 Identifier \\
\midrule
Handshaking lemma $\sum \deg = 2|E|$ & \texttt{handshaking} \\
Bipartition decomposition & \texttt{edgeCount\_decompose} \\
Bipartite edge bound $|E| \le |S|\,|\overline{S}|$ & \texttt{bipartite\_edgeCount\_le} \\
Bipartite bound $4|E| \le n^2$ & \texttt{bipartite\_four\_edgeCount\_le} \\
Exact Mantel deficit identity~\eqref{eq:deficit} & \texttt{exact\_mantel\_deficit} \\
Exact quadratic slack identity~\eqref{eq:quadratic-slack} & \texttt{exact\_mantel\_slack\_identity} \\
Max-degree stability $4|E| + (n-2\Delta)^2 \le n^2$ & \texttt{mantel\_maxDeg\_stability} \\
Mantel's theorem $4|E| \le n^2$ & \texttt{mantel} \\
Floor form $|E| \le \lfloor n^2/4 \rfloor$ & \texttt{mantel\_div} \\
Odd-$n$ bound $|E| \le (n^2 - 1)/4$ & \texttt{mantel\_odd} \\
Degree-sum bound $\sum \deg^2 \le n|E|$ & \texttt{sum\_deg\_sq\_le} \\
Co-degree bound $\sum \deg(n - \deg) \ge n|E|$ & \texttt{sum\_deg\_coDeg\_ge} \\
Mantel via Cauchy--Schwarz & \texttt{mantel\_via\_cauchy\_schwarz} \\
Unified extremal theorem (Thm.~\ref{thm:unified}) & \texttt{completeBipartite\_of\_edgeCount\_eq\_maxDeg\_prod} \\
Even equality iff $K_{n/2, n/2}$ & \texttt{mantel\_eq\_iff\_balanced} \\
Odd equality iff $K_{k, k+1}$ or $K_{k+1, k}$ & \texttt{mantel\_odd\_eq\_iff} \\
Non-bipartite $|E| < \Delta(n - \Delta)$ & \texttt{nonbipartite\_edgeCount\_lt\_maxDeg\_prod} \\
Non-bipartite even $|E| < k^2$ & \texttt{nonbipartite\_edgeCount\_lt\_even} \\
Non-bipartite odd $|E| < k(k+1)$ & \texttt{nonbipartite\_edgeCount\_lt\_odd} \\
Universal non-bipartite $4|E| + 4 \le n^2$ & \texttt{nonbipartite\_four\_edgeCount\_deficit} \\
$K_{a,b}$ triangle-free and $|E|=ab$ & \texttt{completeBipartite\_triangleFree/\_edgeCount} \\
$K_{k,k}$ and $K_{k,k+1}$ sharpness & \texttt{completeBipartite\_balanced/\_odd\_sharp} \\
$C_5$ triangle-free, non-bipartite, $|E|=5$ & \texttt{cycle5\_triangleFree/\_not\_isBipartite/\_edgeCount} \\
$C_5$ AES tightness and Mantel slack & \texttt{cycle5\_aes\_tight}, \texttt{cycle5\_mantel\_slack} \\
\bottomrule
\end{tabular}
\end{table}

\end{document}